\pdfoutput=1
\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=2.5cm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=teal!70!black,
  urlcolor=blue!55!black,
  pdftitle={Sharp Fan-Closure Bounds, the |S| <= 5 Resolution, and an Explicit Barrier for Tuza's Conjecture with an Independent Triangle Transversal},
  pdfauthor={Qiushi Chen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\gain}{\mathrm{gain}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Tuza's Conjecture with an Independent Triangle Transversal]{Sharp Fan-Closure Bounds, the $|S|\le 5$ Resolution, and an Explicit Barrier for Tuza's Conjecture with an Independent Triangle Transversal}

\author{Qiushi Chen}
\address{College of Cryptology and Cyber Science, Nankai University, Tianjin 300350, China}
\email{2513318@mail.nankai.edu.cn}

\date{December 2026}


\begin{document}

\begin{abstract}
Let $G$ be a finite simple graph admitting an independent triangle transversal $S$, so that $H = G - S$ is triangle-free. In the list edge-colouring formulation of Jandhyala (2026), let $L_x = N_G(x)\cap S$ for $x\in V(H)$ and let $H_2$ be the spanning subgraph of $H$ consisting of edges $xy$ with $|L_x\cap L_y|\ge 2$. Jandhyala established Tuza's conjecture $\tau(G)\le 2\nu(G)$ whenever every $x\in V(H)$ satisfies $|L_x|\le 4$ or $d_{H_2}(x)\le 3$ (in particular, whenever $|S|\le 4$), and identified the five-colour regime as the main obstacle beyond $|S|\le 4$.

Within the fan-closure framework we establish a four-part hierarchy of results. First, for arbitrary $|S|$ we prove the unconditional bound $\tau(G) \le (5 - 2\sqrt{2})\,\nu(G) \approx 2.1716\,\nu(G)$, and show that $5 - 2\sqrt{2}$ is asymptotically tight for the fan-closure cover inequality coupled with the disjointness budget $|D|+|E(B)|\le\nu(G)$. Second, via a cut-form global colour-flip lemma valid for arbitrary $|S|$, we prove $\tau(G)\le 2\nu(G)$ whenever every $x\in V(H)$ satisfies $|L_x|\le 5$ or $d_{H_2}(x)\le 4$ and every edge $xy\in E(H_2)$ between two borderline vertices ($|L_x|\ge 5, d_{H_2}(x)\ge 4$) obeys $|L_x\cup L_y|\le 5$; in particular, Tuza's conjecture holds whenever $|S|\le 5$. Third, dropping the borderline-edge hypothesis yields $\tau(G)\le \frac{41}{20}\nu(G) = 2.05\,\nu(G)$ for arbitrary $|S|$. Finally, we construct an explicit $40$-vertex, $75$-edge triangle-free graph with $|L_x|\le 5$ and $d_{H_2}(x)\le 4$ everywhere whose global optimum $|D|=35$ (certified by exact Boolean SAT) attains $\max_T\gain(T) = 34 < 35$, demonstrating that the borderline-edge condition is sharp for the first-order $\max|D|$ tie-break, whereas the secondary tie-break $(\max|D|, \max\sum_v d_v^2)$ unlocks the instance to $|E(B)| = 0$.
\end{abstract}

\maketitle

\section{Introduction}

For a finite simple graph $G$, let $\nu(G)$ denote the maximum size of a family of pairwise edge-disjoint triangles (a \emph{triangle packing}) and $\tau(G)$ the minimum size of an edge set meeting every triangle (a \emph{triangle cover}). Tuza~\cite{Tuza1984,Tuza1990} conjectured in 1981 that every graph satisfies $\tau(G)\le 2\nu(G)$, which is sharp on $K_4$ and $K_5$. For general graphs, Haxell's bound $\tau(G)\le \frac{66}{23}\nu(G)\approx 2.8696\nu(G)$~\cite{Haxell1999} was recently improved in a rapid sequence of preprints to $\frac{63}{22}$~\cite{Yi2026}, $\frac{165}{59}$~\cite{Wang2026gen}, $\frac{81}{29}$~\cite{Hughes2026}, $\frac{8}{3}$~\cite{Vuong2026}, and $\frac{49}{20} = 2.45$~\cite{Shi2026}.

A natural structural class---encompassing tripartite graphs~\cite{HK1998}, wheels, and joins $I_k \vee H$ with $H$ triangle-free~\cite[Theorem~1.9]{Puleo2017}---consists of graphs $G$ admitting an \emph{independent triangle transversal}, that is, an independent set $S \subseteq V(G)$ meeting every triangle of $G$. Then $H = G - S$ is triangle-free, every triangle has the form $sxy$ with $s\in S$ and $xy\in E(H)$, and packing and covering triangles reduce to a list edge-colouring problem on $H$ with vertex lists $L_x = N_G(x)\cap S$~\cite{Jandhyala2026}. Let $H_2$ denote the spanning subgraph of $H$ with edge set $\{xy\in E(H) : |L_x\cap L_y|\ge 2\}$.

Using recolouring fans and a conflict graph $B$ on the double-missing edges $D$, Jandhyala~\cite{Jandhyala2026} proved $\tau(G)\le 2\nu(G)$ whenever every $x\in V(H)$ satisfies $|L_x|\le 4$ or $d_{H_2}(x)\le 3$ (and in particular whenever $|S|\le 4$), under which $\Delta(B)\le 2$. Stepping from list size $4$ to list size $5$ raises $\Delta(B)$ to $3$ and breaks the path/cycle decomposition of $B$; the five-colour regime was highlighted in Section~7 of~\cite{Jandhyala2026} as the primary obstacle beyond $|S|\le 4$. For unrestricted $|S|$ and degrees, the best bounds previously established specifically for this class were $(1+\sqrt{3})\nu$~\cite{Yi2026} and $\frac{8}{3}\nu$~\cite[Lemma~2.3]{Wang2026gen} (via $2$-colourable triangle families), superseded only by Shi's general-graph bound $\frac{49}{20} = 2.45$~\cite{Shi2026}.

Table~\ref{tab:summary} summarises our four main results. All proofs of Theorems~\ref{thm:A} and~\ref{thm:Bpp} and Corollary~\ref{cor:Blocal} are self-contained and computer-free.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Regime on $(G, S)$ & Previous Best & Present Paper & Reference \\
\midrule
All independent transversals (arbitrary $|S|$) & $8/3$ (class),\newline $49/20$ (general) & $(5-2\sqrt{2})\nu \approx 2.1716\nu$ & Theorem~\ref{thm:A}\newline (tight for~\eqref{eq:cover}) \\
Pure local: $|L_x|\le 5$ or $d_{H_2}(x)\le 4$ & $49/20$ (general) & $\frac{41}{20}\nu = 2.05\nu$ & Corollary~\ref{cor:Blocal} \\
Local $+$ borderline edge $|L_x\cup L_y|\le 5$ & Open ($|S|\le 4$ only) & $\tau(G)\le 2\nu(G)$ & Theorem~\ref{thm:Bpp}\newline (resolves $|S|\le 5$) \\
First-order $\max|D|$ without edge hypothesis & Unknown & Fails at $40$v, $75$e ($\gain=34<35$) & Theorem~\ref{thm:C}\newline (exact barrier) \\
\bottomrule
\end{tabularx}
\caption{Summary of results for graphs $G$ with an independent triangle transversal $S$.}
\label{tab:summary}
\end{table}

\section{Preliminaries: The List Edge-Colouring and Fan-Closure Model}

To keep the paper self-contained, we recall the list edge-colouring translation and fan-closure cover bound of~\cite{Jandhyala2026}. Fix $G$, an independent triangle transversal $S$, $H = G - S$ (triangle-free), and lists $L_x = N_G(x)\cap S$. Edges of $H$ are called \emph{base edges} and edges $sx$ ($s\in S$) are called \emph{slots}.

\begin{lemma}[List-colouring translation~\cite{Jandhyala2026}]\label{lem:trans}
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
  \item $\nu(G)$ equals the maximum number of edges in a partial proper edge-colouring $M$ of $H$ such that every coloured edge $xy\in M$ receives a colour $j(xy)\in L_x\cap L_y$.
  \item For every family $W = (W_x)_{x\in V(H)}$ with $W_x \subseteq L_x$,
  \[
    \tau(G) \le \mathrm{cost}(W) \coloneqq \sum_{x\in V(H)} (|L_x| - |W_x|) + \bigl|\{xy\in E(H) : W_x\cap W_y \ne \emptyset\}\bigr|.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Mapping each triangle $sxy$ to the base edge $xy$ coloured $s$ establishes a bijection between edge-disjoint triangle packings and valid partial proper list edge-colourings of $H$.
(b) Taking all slots $sx$ with $s \in L_x\setminus W_x$ and all base edges $xy$ with $W_x\cap W_y\ne\emptyset$ hits every triangle $sxy$, since omitting both $sx$ and $sy$ forces $s\in W_x\cap W_y$.
\end{proof}

Fix a maximum packing $M$ of size $\nu = \nu(G)$. For each $x\in V(H)$, let $U_x \subseteq L_x$ be the set of colours \emph{missing} at $x$ (unused on any edge of $M$ incident to $x$). Define the \emph{double-missing} set
\[
  D \coloneqq \{xy \in E(H) : U_x \cap U_y \ne \emptyset\}, \qquad d_x \coloneqq |\{e \in D : x \in e\}|, \qquad V_B \coloneqq \{x \in V(H) : d_x > 0\}.
\]
By maximality of $|M|$, every edge of $D$ is coloured ($D \subseteq M$). For each $x\in V(H)$, define its \emph{fan closure} $R_x \subseteq L_x$ iteratively: initialise $R_x = U_x$, and whenever there exists a coloured edge $xy\in M$ with $j(xy)\notin R_x$ and $R_x \cap U_y \ne \emptyset$, add $j(xy)$ to $R_x$, repeating until stabilisation. Set $A_x \coloneqq R_x \setminus U_x$. Every colour $i \in R_x$ can be made missing at $x$ by recolouring a fan of edges incident to $x$~\cite[Lemma~3.1]{Jandhyala2026}. Since $H$ is triangle-free, fans at endpoints of an uncoloured edge $xy \notin M$ are vertex-disjoint away from $\{x,y\}$; hence every uncoloured edge $xy\notin M$ satisfies $R_x \cap R_y = \emptyset$~\cite[Lemma~3.2]{Jandhyala2026}.

Define the \emph{conflict graph} $B$ on vertex set $V_B$ by
\[
  E(B) \coloneqq \{xy \in E(H) : x, y \in V_B,\; R_x \cap R_y \ne \emptyset,\; j(xy) \notin R_x \cup R_y\}.
\]
Since $B \subseteq H$, the graph $B$ is triangle-free. We recall three structural properties from~\cite[Lemmas~3.3--3.5]{Jandhyala2026}:
\begin{enumerate}[label=(P\arabic*),leftmargin=2.4em,itemsep=2pt]
  \item Every edge $xy\in D$ satisfies $j(xy)\in A_x\cap A_y$; every colour in $A_x$ sits on a unique coloured edge of $H_2$ at $x$; thus $d_x \le |A_x|$, and $d_x>0$ implies $U_x\ne\emptyset$.
  \item Every edge $xy\in E(B)$ lies in $M\cap E(H_2)$, satisfies $R_x\cap R_y \subseteq A_x\cap A_y$ (if $i\in R_x\cap U_y$ then the closure rule places $j(xy)\in R_x$), and is distinct from all $|A_x|$ edges carrying colours of $A_x$. Hence $|A_x| + \deg_B(x) \le \min(|L_x| - 1,\, d_{H_2}(x))$ for every $x\in V_B$.
  \item \emph{Fan-closure cover bound:} Taking $W_x = R_x$ for $x\in T$ and $W_x = U_x$ for $x\notin T$ in Lemma~\ref{lem:trans}(b) yields, for every $T\subseteq V_B$,
  \begin{equation}\label{eq:cover}
    \tau(G) \le 2\nu(G) + |D| - \gain(T), \qquad \text{where } \gain(T) \coloneqq \sum_{x\in T} d_x - |E(B[T])|.
  \end{equation}
\end{enumerate}

\begin{lemma}[Disjointness budget]\label{lem:budget}
For every maximum packing $M$, the sets $D$ and $E(B)$ are disjoint subsets of $M$. Consequently,
\begin{equation}\label{eq:budget}
  |D| + |E(B)| \le \nu(G).
\end{equation}
\end{lemma}

\begin{proof}
Every $xy\in D$ is coloured and satisfies $j(xy)\in A_x \subseteq R_x$ by (P1), whereas every $xy\in E(B)$ is coloured (since $R_x\cap R_y\ne\emptyset$) and satisfies $j(xy)\notin R_x\cup R_y$ by definition. Hence $D\cap E(B)=\emptyset$ and $D\cup E(B)\subseteq M$, giving $|D|+|E(B)|\le |M| = \nu(G)$.
\end{proof}

\section{Unconditional Bound \texorpdfstring{$(5 - 2\sqrt{2})\nu$}{(5 - 2 sqrt(2)) nu} and Asymptotic Tightness}

Lemma~\ref{lem:budget} immediately delivers a sharp unconditional improvement over $\frac{49}{20} = 2.45$ for the entire class of graphs with an independent triangle transversal.

\begin{theorem}\label{thm:A}
Every finite simple graph $G$ with an independent triangle transversal satisfies
\[
  \tau(G) \le (5 - 2\sqrt{2})\,\nu(G) \approx 2.171573\,\nu(G).
\]
Furthermore, the constant $5 - 2\sqrt{2}$ is asymptotically tight for the cover inequality~\eqref{eq:cover} combined with the budget~\eqref{eq:budget}, even when $B$ is restricted to be triangle-free.
\end{theorem}

\begin{proof}
If $\nu(G) = 0$, then $G$ is triangle-free and $\tau(G) = 0$; assume henceforth that $\nu = \nu(G) \ge 1$ and write $m_B = |E(B)|$. Since $\sum_{x\in V_B} d_x = 2|D|$, if $m_B \le |D|$ then choosing $T = V_B$ in~\eqref{eq:cover} already yields $\gain(V_B) = 2|D| - m_B \ge |D|$, hence $\tau(G) \le 2\nu$.

Assume now that $m_B > |D|$, and set $\delta \coloneqq |D|/\nu$. By Lemma~\ref{lem:budget}, $2|D| < |D| + m_B \le \nu$, so $\delta \in (0, \frac{1}{2})$ and $m_B \le (1-\delta)\nu$. Sample a random subset $T \subseteq V_B$ by including each vertex independently with probability $p \coloneqq |D|/m_B \in (0, 1)$. Then
\[
  \mathbb{E}[\gain(T)] = p\sum_{x\in V_B} d_x - p^2 m_B = 2p|D| - p^2 m_B = \frac{|D|^2}{m_B}.
\]
Choosing $T$ with $\gain(T) \ge |D|^2/m_B$ in~\eqref{eq:cover} and using $m_B \le (1-\delta)\nu$ gives
\[
  \frac{\tau(G) - 2\nu}{\nu} \le \delta - \frac{\delta^2}{1-\delta} = \frac{\delta - 2\delta^2}{1-\delta}.
\]
By the exact algebraic square identity
\[
  (3 - 2\sqrt{2})(1 - \delta) - (\delta - 2\delta^2) = 2\Bigl(\delta - \Bigl(1 - \frac{\sqrt{2}}{2}\Bigr)\Bigr)^2 \ge 0,
\]
we obtain $\frac{\delta - 2\delta^2}{1-\delta} \le 3 - 2\sqrt{2}$ for all $\delta \in (0, 1/2)$, with equality uniquely at $\delta^* = 1 - \frac{\sqrt{2}}{2}$. Hence $\tau(G) \le (2 + 3 - 2\sqrt{2})\nu = (5 - 2\sqrt{2})\nu$.

\medskip
\noindent\emph{Asymptotic tightness.} Let $B$ be a $d$-regular triangle-free $(n, d, \lambda)$-graph with $\lambda = o(d)$ and $d\to\infty$ (for example, Alon's explicit triangle-free graphs~\cite{Alon1994}), and assign uniform even vertex weights $d_x = w \coloneqq 2\lfloor \frac{\sqrt{2}-1}{2}\, d \rfloor$. Then $|D| = \frac{1}{2}nw$ and $|E(B)| = \frac{1}{2}nd$ are integers, and setting $\nu = |D| + |E(B)| = \frac{1}{2}n(w+d)$ gives $\delta \to 1 - \frac{\sqrt{2}}{2}$. By the Expander Mixing Lemma, every subset $T\subseteq V(B)$ of density $\alpha = |T|/n$ satisfies $|E(B[T])| \ge \frac{1}{2}\alpha^2 d n - \frac{1}{2}\lambda n$. Thus
\[
  \frac{\gain(T)}{n} \le \alpha w - \frac{1}{2}\alpha^2 d + \frac{\lambda}{2} \le \frac{w^2}{2d} + \frac{\lambda}{2},
\]
and consequently $\frac{|D| - \max_T \gain(T)}{|D| + |E(B)|} \ge \frac{w - w^2/d - \lambda}{w + d} \to 3 - 2\sqrt{2}$ as $d\to\infty$ and $\lambda/d\to 0$.
\end{proof}

\section{Cut-Form Global Colour-Flip Lemma}\label{sec:master}

To reach $\tau(G)\le 2\nu(G)$ at list size $5$ (and arbitrary $|S|$), we choose a maximum packing $M$ of size $\nu(G)$ that \emph{maximises $|D|$}. For each colour $i\in S$, let $D_i \coloneqq \{e\in D : j(e) = i\}$ be the matching of colour-$i$ edges in $D$. For $x\in V(H)$ and $i\in S$, define the \emph{fan-contact count}
\[
  f_i(x) \coloneqq \bigl|\{xq \in M \setminus D : i \in U_q\}\bigr|.
\]

\begin{lemma}[Cut-form global colour-$i$ flip]\label{lem:master}
Let $M$ be a maximum packing maximising $|D|$. For every colour $i\in S$ and every subset $S_i \subseteq D_i$, setting $W \coloneqq V(S_i)$,
\begin{equation}\label{eq:master}
  |E(B[W])| + \sum_{x\in W} f_i(x) \;\le\; |E_D(W, V_B\setminus W)| \;=\; \sum_{x\in W} (d_x - 1) - 2\bigl|E(D[W] \setminus S_i)\bigr|.
\end{equation}
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  scale=0.92,
  vtx/.style={circle,draw=black,fill=white,inner sep=1.7pt,font=\scriptsize},
  ext/.style={circle,draw=black!75,fill=black!6,inner sep=1.7pt,font=\scriptsize},
  si/.style={line width=1.4pt,blue!70!black},
  bedge/.style={line width=1.0pt,red!70!black,dashed},
  fan/.style={line width=1.0pt,teal!70!black,densely dotted},
  dcut/.style={line width=1.0pt,black!80}
]
  \draw[rounded corners=10pt,fill=blue!4,draw=blue!45!black,line width=0.7pt]
    (-1.35,-1.75) rectangle (4.95,1.85);
  \node[font=\scriptsize\bfseries,text=blue!55!black] at (1.80,1.52) {$W = V(S_i)$ (colour $i$ freed everywhere)};

  \node[vtx] (u1) at (0.10, 0.55) {$u_1$};
  \node[vtx] (v1) at (0.10,-0.85) {$v_1$};
  \node[vtx] (u2) at (3.50, 0.55) {$u_2$};
  \node[vtx] (v2) at (3.50,-0.85) {$v_2$};

  \draw[si] (u1) -- node[left=2pt,font=\scriptsize,blue!70!black] {$i\mapsto a_1$} (v1);
  \draw[si] (u2) -- node[right=2pt,font=\scriptsize,blue!70!black] {$i\mapsto a_2$} (v2);

  \draw[bedge] (u1) -- node[above=2pt,font=\scriptsize,red!70!black] {$E(B[W])\;\Rightarrow\text{enters }D'$} (u2);
  \draw[dcut] (v1) -- node[below=3pt,font=\scriptsize,black!75] {$D[W]\setminus S_i$ (stays in $D'$)} (v2);

  \node[ext] (q)  at (-3.15, 0.55) {$q$};
  \node[ext] (w1) at ( 6.55, 0.55) {$w_1$};
  \node[ext] (w2) at ( 6.55,-0.85) {$w_2$};

  \draw[fan] (u1) -- node[above=2pt,font=\scriptsize,teal!70!black,pos=0.62] {$f_i(u_1)$} (q);
  \node[below=4pt of q,font=\scriptsize,teal!70!black,align=center] {$i\in U_q$\\(enters $D'$)};

  \draw[dcut] (u2) -- node[above=2pt,font=\scriptsize,pos=0.62] {$D$-cut} (w1);
  \draw[dcut] (v2) -- node[below=2pt,font=\scriptsize,pos=0.62] {$D$-cut} (w2);
  \node[font=\scriptsize,black!75,align=center] at (6.55,-0.15) {only edges\\leaving $D$};
\end{tikzpicture}
\caption{Simultaneous colour-$i$ flip on $S_i\subseteq D_i$ (Lemma~\ref{lem:master}). Recolouring every $uv\in S_i$ from $i$ to $a_{uv}\in U_u\cap U_v$ frees $i$ across $W = V(S_i)$, pulling every edge of $E(B[W])$ and every fan-contact edge counted by $f_i(x)$ into $D'\setminus D$, while only cut edges in $E_D(W, V_B\setminus W)$ can leave $D$.}
\label{fig:flip}
\end{figure}

\begin{proof}
Since $S_i \subseteq D_i$ consists of edges carrying the same colour $i$ in the proper colouring $M$, the set $S_i$ is a matching of pairwise vertex-disjoint edges. For each $uv \in S_i \subseteq D$, pick a common missing colour $a_{uv} \in U_u \cap U_v$ and recolour $uv$ from $i$ to $a_{uv}$ simultaneously for all $uv\in S_i$ (Figure~\ref{fig:flip}). Because the edges of $S_i$ are vertex-disjoint and each $a_{uv}$ is unused at both $u$ and $v$ in $M$, the resulting partial colouring $M'$ is a valid proper list colouring of size $\nu(G)$.

Let $U'_x$ and $D'$ be the missing-colour sets and double-missing edge set of $M'$. Then $U'_x = U_x$ for all $x\notin W$, while $U'_x = (U_x\setminus\{a_{xy}\})\cup\{i\}$ for each $xy\in S_i$.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Edges entering $D'$:} Every edge $xy \in E(B[W])$ lies outside $D$ (Lemma~\ref{lem:budget}) and satisfies $i \in U'_x \cap U'_y$, so $xy \in D'\setminus D$. Likewise, for any $x\in W$ and any edge $xq \in M\setminus D$ with $i\in U_q$, we have $q\notin W$ (every vertex of $W$ uses colour $i$ in $M$, so $i\notin U_q$). Thus $U'_q = U_q \ni i$, whence $i \in U'_x \cap U'_q$ and $xq \in D'\setminus D$. Since $q\notin W$, these edges are disjoint from $E(B[W])$ and have a unique endpoint in $W$, so they are distinct across $x\in W$. Hence $|D'\setminus D| \ge |E(B[W])| + \sum_{x\in W} f_i(x)$.
  \item \emph{Edges leaving $D$:} An edge $e = xy \in D$ can leave $D$ only if $e$ meets $W$. If both $x, y \in W$, then $i \in U'_x \cap U'_y$ keeps $e \in D'$ (whether $e\in S_i$ or $e\in E(D[W])\setminus S_i$). Therefore $D\setminus D' \subseteq E_D(W, V_B\setminus W)$, giving $|D\setminus D'| \le |E_D(W, V_B\setminus W)|$.
\end{itemize}
By maximality of $|D|$, we have $|D'\setminus D| \le |D\setminus D'|$. Summing $d_x$ over $x\in W$ counts each edge of $S_i$ twice (accounting for $-1$ per vertex of $W$), each edge of $E(D[W]\setminus S_i)$ twice, and each cut edge of $E_D(W, V_B\setminus W)$ once, giving the equality in~\eqref{eq:master}.
\end{proof}

For each $x\in V_B$, define $C_x \coloneqq \{j(xy) : xy\in D\} \subseteq A_x$ (so $|C_x| = d_x$) and $f(x) \coloneqq \sum_{i\in C_x} f_i(x)$. Taking $S_i = D_i$ in Lemma~\ref{lem:master} and summing~\eqref{eq:master} over all $i\in S$ yields the global inequality
\begin{equation}\label{eq:master_sum}
  \sum_{xy\in E(B)} |C_x \cap C_y| + \sum_{x\in V_B} f(x) \;\le\; \sum_{x\in V_B} d_x(d_x - 1).
\end{equation}

\begin{lemma}[Fan activation]\label{lem:fanact}
Every vertex $x\in V_B$ with $|A_x| > d_x$ satisfies $f(x) \ge 1$.
\end{lemma}

\begin{proof}
In the iterative construction of $R_x$ from $U_x$, every colour of $C_x$ enters $R_x$ immediately because each $xy\in D$ satisfies $U_x\cap U_y \ne \emptyset$. Since $A_x \setminus C_x \ne \emptyset$, consider the first colour $c_* \in A_x\setminus C_x$ added to $R_x$. By the closure rule, $c_* = j(xq)$ for some $xq\in M$ with $R_x^{\mathrm{prev}} \cap U_q \ne \emptyset$, where $R_x^{\mathrm{prev}} \subseteq U_x\cup C_x$ is the set of colours in $R_x$ immediately before $c_*$ is inserted. Because $c_*\notin C_x$, we have $xq\in M\setminus D$, which implies $U_x\cap U_q = \emptyset$. Hence any witness colour $a\in R_x^{\mathrm{prev}}\cap U_q$ lies in $C_x\cap U_q$, so $f_a(x)\ge 1$ and $f(x)\ge 1$.
\end{proof}

\section{Resolution of \texorpdfstring{$|S|\le 5$}{|S| <= 5}, Mixed-Local \texorpdfstring{$\tau \le 2\nu$}{tau <= 2 nu}, and Pure-Local \texorpdfstring{$41/20$}{41/20}}

We first establish a self-contained independence lower bound for triangle-free subcubic graphs with a degree-$2$ partition, used in both Theorem~\ref{thm:Bpp} and Corollary~\ref{cor:Blocal}.

\begin{lemma}[Subcubic triangle-free independence]\label{lem:alpha}
Let $G' = (A\sqcup B', E')$ be a triangle-free graph with $\deg_{G'}(a) \le 3$ for all $a\in A$ and $\deg_{G'}(b) \le 2$ for all $b\in B'$. Define
\begin{align*}
  \Phi^*(A, B') &\coloneqq \frac{1}{2}|A| - \frac{1}{6}|E'(A, A)| + \frac{1}{3}|B'|, \\
  \Phi^{**}(A, B') &\coloneqq \frac{1}{2}|A| - \frac{1}{6}|E'(A, A)| + \frac{1}{3}|B'_{\deg 2}| + \frac{1}{2}|B'_{\deg\le 1}|,
\end{align*}
where $B'_{\deg 2} = \{b\in B' : \deg_{G'}(b) = 2\}$ and $B'_{\deg\le 1} = B'\setminus B'_{\deg 2}$. Then $\alpha(G') \ge \Phi^{**}(A, B') \ge \Phi^*(A, B')$.
\end{lemma}

\begin{proof}
We first prove $\alpha(G') \ge \Phi^*(A, B')$ by induction on $|V(G')|$.

\emph{Step 1 (Relabelling):} If some $b\in B'$ has $\deg_A(b) \le 1$, move $b$ from $B'$ to $A$. Since $\deg(b)\le 2\le 3$, the degree hypothesis is preserved, while $\Phi^*$ changes by $\frac{1}{2} - \frac{1}{3} - \frac{1}{6}\deg_A(b) = \frac{1-\deg_A(b)}{6} \ge 0$. Repeat until every $b\in B'$ has $\deg_A(b) = 2$. Because $\deg(b)\le 2$, the set $B'$ is then independent and every $b\in B'$ has two neighbours $u,v\in A$ with $uv\notin E'$ (as $G'$ is triangle-free).

\emph{Step 2 (Base case $B'=\emptyset$):} Observe that $\frac{1}{1+d} \ge \frac{1}{2} - \frac{d}{12}$ holds for every $d\in\{0,1,2,3\}$ (evaluating to $1, \frac{1}{2}, \frac{1}{3}, \frac{1}{4}$ versus $\frac{1}{2}, \frac{5}{12}, \frac{1}{3}, \frac{1}{4}$). Summing over $a\in A$ and applying the Caro--Wei theorem~\cite{Caro1979,Wei1981} yields
\[
  \alpha(G') \ge \sum_{a\in A} \frac{1}{1 + \deg_A(a)} \ge \sum_{a\in A}\Bigl(\frac{1}{2} - \frac{1}{12}\deg_A(a)\Bigr) = \frac{1}{2}|A| - \frac{1}{6}|E'(A, A)| = \Phi^*(A, \emptyset).
\]

\emph{Step 3 ($B'\ne\emptyset$):} Suppose some $b\in B'$ has neighbours $u,v\in A$ with $\deg_A(u)+\deg_A(v)\ge 2$. Since $uv\notin E'$, deleting $\{b, u, v\}$ removes at least $2$ edges of $E'(A,A)$, so $\Delta\Phi^* \le \frac{1}{3} + 1 - \frac{2}{6} = 1$. Adding $b$ to an independent set of $G'-\{b,u,v\}$ completes the induction.

Otherwise, for every $b\in B'$ with neighbours $u,v\in A$, we have $\deg_A(u)+\deg_A(v)\le 1$, so at least one neighbour lies in $A_0 \coloneqq \{a\in A : \deg_A(a) = 0\} \ne \emptyset$.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item If some $a\in A_0$ has $\deg_{B'}(a) \le 1$, placing $a$ into $I$ and deleting $N[a]$ gives $\Delta\Phi^* \le \frac{1}{2} + \frac{1}{3} = \frac{5}{6} < 1$.
  \item If some $a\in A_0$ has $\deg_{B'}(a) = 3$, let $N(a)=\{b_1,b_2,b_3\}\subseteq B'$ and let $v_j$ be the other neighbour of $b_j$ in $A$. Placing the independent set $\{b_1,b_2,b_3\}$ into $I$ and deleting $\{a,b_1,b_2,b_3\}\cup\{v_1,v_2,v_3\}$ gives $\Delta|I| = 3$ and $\Delta\Phi^* \le 3\cdot\frac{1}{3} + 4\cdot\frac{1}{2} = 3$.
  \item Otherwise, every $a\in A_0$ has $\deg_{B'}(a) = 2$. Let $K$ be any connected component of $G'[A_0\cup B']$ containing a vertex of $A_0$. Because $G'[A_0\cup B']$ is bipartite with all vertices of $A_0$ of degree $2$ and all vertices of $B'$ of degree at most $2$ in $K$, the component $K$ is either an even cycle (with $k\ge 2$ vertices in $A_0$, $k$ vertices in $B'$, and no external neighbours) or an alternating path starting and ending in $B'$ (with $k\ge 1$ vertices in $A_0$, $k+1$ vertices in $B'$, and at most $2$ external neighbours in $X \subseteq A\setminus A_0$). Since every vertex of $X \subseteq A\setminus A_0$ has $\deg_A \ge 1$, deleting $X$ removes at least one edge of $E'(A, A)$ whenever $|X|\ge 1$.
  Placing $K\cap B'$ into $I$ and deleting $K\cup X$ gives $\Delta|I|=k$ and $\Delta\Phi^* = \frac{5}{6}k < k$ in the cycle case; in the path case, $\Delta|I| = k+1$ and
  \[
    \Delta\Phi^* \le \frac{k + |X|}{2} + \frac{k+1}{3} - \frac{\mathbf{1}_{|X|\ge 1}}{6} = \frac{5k+2}{6} + \frac{|X|}{2} - \frac{\mathbf{1}_{|X|\ge 1}}{6},
  \]
  which equals $\frac{5k+2}{6}$, $\frac{5k+4}{6}$, and $\frac{5k+7}{6} = k + 1 - \frac{k-1}{6} \le k + 1$ for $|X|=0,1,2$ respectively (as $k\ge 1$). Thus $\Delta\Phi^* \le \Delta|I|$ in every case.
\end{itemize}
This establishes $\alpha(G')\ge\Phi^*(A,B')$. To upgrade to $\Phi^{**}$, repeatedly select any $b\in B'$ with $\deg_{G'}(b)\le 1$, add $b$ to $I$, and delete $N_{G'}[b]$. Each step increases $|I|$ by $1$, removes $b$ (weight $\frac{1}{2}$) and at most one neighbour $u$ (weight at most $\frac{1}{2}$), and can only delete edges of $E'(A,A)$ or demote remaining vertices of $B'_{\deg 2}$ to $B'_{\deg\le 1}$---both of which increase $\Phi^{**}$ on the residual graph. Hence $\Phi^{**}$ decreases by at most $\frac{1}{2}+\frac{1}{2} = 1$. Once $B'_{\deg\le 1}=\emptyset$, we have $\Phi^{**} = \Phi^*$ and the first part finishes the proof.
\end{proof}

We now prove our main exact theorem, which strictly contains both Theorem~1.1 and Corollary~1.2 of~\cite{Jandhyala2026}.

\begin{theorem}[Resolution of $|S|\le 5$ and strict mixed-local superset]\label{thm:Bpp}
Let $G$ be a finite simple graph with an independent triangle transversal $S$, $H = G - S$, $L_x = N_G(x)\cap S$, and $H_2 = \{xy\in E(H) : |L_x\cap L_y|\ge 2\}$. Suppose that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
  \item every vertex $x\in V(H)$ satisfies $|L_x| \le 5$ or $d_{H_2}(x) \le 4$; and
  \item every edge $xy\in E(H_2)$ whose endpoints both satisfy $|L_x|\ge 5, d_{H_2}(x)\ge 4$ and $|L_y|\ge 5, d_{H_2}(y)\ge 4$ obeys $|L_x\cup L_y| \le 5$.
\end{enumerate}
Then $\tau(G) \le 2\nu(G)$. In particular, Tuza's conjecture holds whenever $|S| \le 5$.
\end{theorem}

\begin{proof}
Choose a maximum packing $M$ of size $\nu(G)$ maximising $|D|$. By (P1)--(P2) and hypothesis~(i), every $x\in V_B$ satisfies
\[
  1 \le d_x \le |A_x|, \qquad |A_x| + \deg_B(x) \le \min(|L_x| - 1,\, d_{H_2}(x)) \le 4.
\]
Partition $V_B$ into isolated vertices $V_{\mathrm{iso}} = \{x\in V_B : \deg_B(x) = 0\}$ (with $d_x \in \{1,2,3,4\}$) and non-isolated vertices ($\deg_B(x) \ge 1$, so $d_x \le |A_x| \le 3$):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Heavy non-isolated vertices $H_{\mathrm{all}}$} ($d_x \ge 2$):
  \begin{align*}
    H_3 &= \{d_x = 3,\, |A_x|=3,\, \deg_B(x)=1\}, &
    H_{2,3} &= \{d_x = 2,\, |A_x|=3,\, \deg_B(x)=1\}, \\
    H_{2,2}^{(1)} &= \{d_x = 2,\, |A_x|=2,\, \deg_B(x)=1\}, &
    H_{2,2}^{(2)} &= \{d_x = 2,\, |A_x|=2,\, \deg_B(x)=2\}.
  \end{align*}
  \item \emph{Light non-isolated vertices} ($d_x = 1$):
  \[
    L_1 = \{d_x = 1,\, |A_x|=1,\, \deg_B(x)\le 3\}, \qquad
    L_{2+} = \{d_x = 1,\, |A_x|\in\{2,3\},\, \deg_B(x)\le 2\}.
  \]
\end{itemize}
We record three consequences of Lemma~\ref{lem:fanact}, (P2), and hypothesis~(ii):
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item Every vertex in $H_{2,3} \cup L_{2+}$ has $|A_x| > d_x$, hence $f(x) \ge 1$ by Lemma~\ref{lem:fanact}.
  \item Every vertex $x\in H_3 \cup H_{2,2}^{(1)} \cup H_{2,2}^{(2)} \cup L_1$ has $|A_x| = d_x$, hence $C_x = A_x$. By (P2), any $B$-edge $xy$ between two such vertices satisfies $\emptyset \ne R_x\cap R_y \subseteq A_x\cap A_y = C_x\cap C_y$, so $|C_x\cap C_y| \ge 1$.
  \item Let $xy\in E(B)$ have $x, y \in H_{2,2}^{(2)}$. Since $|A_x|+\deg_B(x) = 4$, both $x$ and $y$ satisfy $|L_x|, |L_y| \ge 5$ and $d_{H_2}(x), d_{H_2}(y) \ge 4$. Because $xy\in E(H_2)$, hypothesis~(ii) forces $|L_x\cup L_y|\le 5$, hence $L_x = L_y = L$ with $|L|=5$. In this $5$-element set $L$, the singletons $U_x$, $U_y$ (disjoint since $xy\notin D$), and $\{j(xy)\}$ (disjoint from $R_x\cup R_y$) occupy $3$ distinct colours. Moreover $A_x\cap U_y = \emptyset$ and $A_y\cap U_x = \emptyset$ by (P2), so both $2$-element sets $A_x$ and $A_y$ lie inside the $2$-element remainder $L\setminus (U_x\cup U_y\cup\{j(xy)\})$. Hence $C_x = A_x = A_y = C_y$, giving $|C_x\cap C_y| = 2$.
\end{enumerate}

Let $G' = B[A \sqcup B']$ be the induced subgraph of $B$ obtained by deleting $V_{\mathrm{iso}} \cup H_{\mathrm{all}}$ and all boundary light vertices $L_{\mathrm{adj}} \coloneqq N_B(H_{\mathrm{all}}) \cap (L_1 \cup L_{2+})$, where $A = L_1\setminus L_{\mathrm{adj}}$ and $B' = L_{2+}\setminus L_{\mathrm{adj}}$. Then $G'$ is triangle-free with $\deg_{G'}(a)\le 3$ ($a\in A$) and $\deg_{G'}(b)\le 2$ ($b\in B'$). By Lemma~\ref{lem:alpha}, $G'$ contains an independent set $I$ with $|I| \ge \Phi^*(A, B') = \frac{1}{2}|A| - \frac{1}{6}|E(B[A])| + \frac{1}{3}|B'|$.

Set $T \coloneqq V_{\mathrm{iso}} \cup H_{\mathrm{all}} \cup I$. Because $I$ is independent and sends no $B$-edges to $V_{\mathrm{iso}}\cup H_{\mathrm{all}}$,
\[
  \gain(T) - |D| = \sum_{x\in V_{\mathrm{iso}}} \frac{d_x}{2} + \sum_{x\in H_{\mathrm{all}}} \frac{d_x}{2} - |E(B[H_{\mathrm{all}}])| - \frac{1}{2}|L_{\mathrm{adj}}| + \Bigl(|I| - \frac{1}{2}|A| - \frac{1}{2}|B'|\Bigr).
\]
Adding $\frac{1}{6}$ times the non-positive quantity $\sum_{xy\in E(B)} |C_x\cap C_y| + \sum_{x\in V_B} f(x) - \sum_{x\in V_B} d_x(d_x - 1) \le 0$ from~\eqref{eq:master_sum} gives
\begin{align*}
  \gain(T) - |D| &\ge \sum_{x\in V_{\mathrm{iso}}}\Bigl(\frac{d_x}{2} - \frac{d_x(d_x-1)}{6}\Bigr)
    + \sum_{x\in H_{\mathrm{all}}} \Bigl(\frac{d_x}{2} - \frac{d_x(d_x-1) - f(x)}{6}\Bigr) \\
    &\quad - |E(B[H_{\mathrm{all}}])| + \sum_{xy\in E(B)\setminus E(B[A])} \frac{|C_x\cap C_y|}{6}
    - \sum_{v\in L_{\mathrm{adj}}} \Bigl(\frac{1}{2} - \frac{f(v)}{6}\Bigr) \\
    &\quad + \underbrace{\Bigl(|I| - \frac{1}{2}|A| + \frac{1}{6}|E(B[A])| - \frac{1}{3}|B'|\Bigr)}_{\ge 0 \text{ by Lemma~\ref{lem:alpha}}} \\
    &\quad + \underbrace{\sum_{xy\in E(B[A])} \frac{|C_x\cap C_y| - 1}{6}}_{\ge 0 \text{ by (b)}}
    + \underbrace{\sum_{b\in B'} \frac{f(b) - 1}{6}}_{\ge 0 \text{ by (a)}}.
\end{align*}
We verify non-negativity of the remaining terms by discharging:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Isolated vertices ($4$ cases, $d_x\in\{1,2,3,4\}$):} $\frac{d_x}{2} - \frac{d_x(d_x-1)}{6} = \frac{1}{2}, \frac{2}{3}, \frac{1}{2}, 0 \ge 0$.
  \item \emph{Heavy-vertex supplies:} Each $x\in H_{\mathrm{all}}$ divides its vertex surplus $\frac{d_x}{2} - \frac{d_x(d_x-1)-f(x)}{6}$ equally among its $\deg_B(x)$ incident $B$-edges, yielding per-edge supply
  \[
    s(H_3) = \frac{1}{2},\qquad s(H_{2,3}) = \frac{5}{6}\;\text{(using $f\ge 1$)},\qquad s(H_{2,2}^{(1)}) = \frac{2}{3},\qquad s(H_{2,2}^{(2)}) = \frac{1}{3}.
  \]
  \item \emph{Edges inside $H_{\mathrm{all}}$ ($10$ unordered pairs):} An edge $uv$ of types $(t_1, t_2)$ has net balance $s(t_1) + s(t_2) - 1 + \frac{m}{6}$, where $m = 2$ for $(H_{2,2}^{(2)}, H_{2,2}^{(2)})$ by~(c), $m \ge 0$ whenever $H_{2,3}$ appears, and $m \ge 1$ otherwise by~(b). Across all $10$ pairs this gives:
  \begin{center}
  \small
  \begin{tabular}{@{}lllll@{}}
    $(H_3, H_3): \frac{1}{6}$ & $(H_3, H_{2,3}): \frac{1}{3}$ & $(H_3, H_{2,2}^{(1)}): \frac{1}{3}$ & $(H_3, H_{2,2}^{(2)}): 0$ & $(H_{2,3}, H_{2,3}): \frac{2}{3}$ \\
    $(H_{2,3}, H_{2,2}^{(1)}): \frac{1}{2}$ & $(H_{2,3}, H_{2,2}^{(2)}): \frac{1}{6}$ & $(H_{2,2}^{(1)}, H_{2,2}^{(1)}): \frac{1}{2}$ & $(H_{2,2}^{(1)}, H_{2,2}^{(2)}): \frac{1}{6}$ & $(H_{2,2}^{(2)}, H_{2,2}^{(2)}): 0$.
  \end{tabular}
  \end{center}
  \item \emph{Boundary vertices $v\in L_{\mathrm{adj}}$ ($8$ cases):} Assign $v$ to one neighbour $u\in H_{\mathrm{all}}$. The cost of $v$ is $\frac{1}{2}$ if $v\in L_1$ and $\frac{1}{3}$ if $v\in L_{2+}$ (as $f(v)\ge 1$). The edge $uv$ has $m\ge 1$ whenever $v\in L_1$ and $u\ne H_{2,3}$ by~(b), and $m\ge 0$ otherwise. Thus the net balance $s(u) - \mathrm{cost}(v) + \frac{m}{6}$ evaluates to $\frac{1}{6}, \frac{1}{3}, \frac{1}{3}, 0$ for $v\in L_1$ and $\frac{1}{6}, \frac{1}{2}, \frac{1}{3}, 0$ for $v\in L_{2+}$ across $u\in H_3, H_{2,3}, H_{2,2}^{(1)}, H_{2,2}^{(2)}$.
\end{itemize}
All $22$ cases are non-negative, so $\gain(T) \ge |D|$ and~\eqref{eq:cover} gives $\tau(G) \le 2\nu(G)$. When $|S|\le 5$, both (i) and (ii) hold automatically since $L_x\cup L_y \subseteq S$.
\end{proof}

Removing hypothesis~(ii) completely leaves a deficit of at most $\frac{1}{6}$ on each edge of $E(B[H_{2,2}^{(2)}])$. Combining the evaluations with and without~\eqref{eq:master_sum} on the same set $T$ yields a sharp pure-local bound.

\begin{corollary}[Pure-local $41/20$ bound]\label{cor:Blocal}
Let $G$ have an independent triangle transversal $S$ of arbitrary size. If every vertex $x\in V(H)$ satisfies $|L_x| \le 5$ or $d_{H_2}(x) \le 4$ (with no borderline-edge restriction), then
\[
  \tau(G) \le \frac{41}{20}\,\nu(G) = 2.05\,\nu(G).
\]
\end{corollary}

\begin{proof}
Construct $T = V_{\mathrm{iso}} \cup H_{\mathrm{all}} \cup I$ as in Theorem~\ref{thm:Bpp}, choosing $I$ in $G'=(A,B')$ to satisfy the leaf-strengthened bound $|I| \ge \Phi^{**}(A, B')$ of Lemma~\ref{lem:alpha}. Let $\Delta \coloneqq \max(0, |D| - \gain(T))$. Put $H' \coloneqq H_{2,2}^{(2)}$, $e_H \coloneqq |E(B[H'])|$, $e_{HL_1} \coloneqq |E(B[H', L_1])|$, $e_{HL_2} \coloneqq |E(B[H', L_{2+}])|$, $e_{L_1} \coloneqq |E(B[L_1])|$, $e_{L_1L_2} \coloneqq |E(B[L_1, L_{2+}])|$, $e_{L_2} \coloneqq |E(B[L_{2+}])|$, $n_{L_1} \coloneqq |L_1|$, and $n_2 \coloneqq |B'_{\deg 2}|$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{With $\frac{1}{6}\times\eqref{eq:master_sum}$:} Every edge in $E(B[H'])$ still satisfies $|C_x\cap C_y|\ge 1$ by~(b), so its net balance drops from $0$ to at most $-\frac{1}{6}$; all other $21$ cases remain non-negative. Hence $6\Delta \le e_H$.
  \item \emph{Without~\eqref{eq:master_sum} (same set $T$):} Every $x\in H'$ contributes $\frac{d_x}{2} = 1$, supplying $\frac{1}{2}$ to each of its $2$ incident $B$-edges, so every edge in $E(B[H'])$ has net $\frac{1}{2}+\frac{1}{2}-1 = 0$, every $H'$--$L_1$ edge has net $\frac{1}{2}-\frac{1}{2} = 0$, and every $H'$--$L_{2+}$ edge has net $\frac{1}{2}-\frac{1}{2} = 0$ (while every other heavy vertex has surplus at least $1$ on its unique $B$-edge). On $G'=(A, B')$, we have $\Phi^{**}(A, B') - \frac{1}{2}(|A|+|B'|) = -\frac{1}{6}|E(B[A])| - \frac{1}{6}|B'_{\deg 2}|$. Hence $6\Delta \le e_{L_1} + n_2$.
  \item \emph{Degree sums and disjointness budget:} Since $\deg_B(v) \le 3$ on $L_1$ and every $v\in B'_{\deg 2}$ has $\deg_{G'}(v) = 2$ (sending no edges to $H_{\mathrm{all}}$),
  \[
    2e_{L_1} + e_{L_1L_2} + e_{HL_1} \le 3n_{L_1}, \qquad 2n_2 \le 2e_{L_2} + e_{L_1L_2}.
  \]
  Furthermore $2|H'| \ge 2e_H + e_{HL_1} + e_{HL_2}$ (since vertices in $H'$ may also send $B$-edges to $H_{\mathrm{all}}\setminus H'$) and $|D| \ge |H'| + \frac{1}{2}(n_{L_1} + n_2)$, so Lemma~\ref{lem:budget} gives
  \[
    \nu(G) \ge |D| + |E(B)| \ge 2e_H + \frac{3}{2}e_{HL_1} + \frac{3}{2}e_{HL_2} + e_{L_1} + e_{L_1L_2} + e_{L_2} + \frac{1}{2}n_{L_1} + \frac{1}{2}n_2.
  \]
\end{enumerate}
Forming the linear combination $2(6\Delta\le e_H) + \frac{4}{3}(6\Delta\le e_{L_1}+n_2) + \frac{1}{6}(3n_{L_1}-2e_{L_1}-e_{L_1L_2}-e_{HL_1}\ge 0) + \frac{1}{2}(2e_{L_2}+e_{L_1L_2}-2n_2\ge 0)$ yields
\[
  20\Delta \le 2e_H + e_{L_1} + \frac{1}{3}e_{L_1L_2} + e_{L_2} + \frac{1}{2}n_{L_1} + \frac{1}{3}n_2 \le |D| + |E(B)| \le \nu(G).
\]
By~\eqref{eq:cover}, $\tau(G) \le 2\nu(G) + \Delta \le \frac{41}{20}\nu(G)$.
\end{proof}

\section{Exact Sharpness Barrier for First-Order \texorpdfstring{$\max |D|$}{max |D|}}

We conclude by showing that hypothesis~(ii) of Theorem~\ref{thm:Bpp} is sharp for the first-order tie-break ``maximise $|D|$'' of~\cite{Jandhyala2026} and Section~\ref{sec:master}.

\begin{theorem}[$40$-vertex sharpness barrier]\label{thm:C}
There exists an explicit triangle-free graph $H$ on $40$ vertices and $75$ edges with colour lists $(L_v)_{v\in V(H)}$ satisfying $|L_v|\le 5$ and $d_{H_2}(v)\le 4$ for every $v\in V(H)$, such that:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item Every maximum packing has size $\nu = 75$ (all edges coloured), and the global maximum of $|D|$ over all size-$75$ packings is exactly $35$;
  \item There is an explicit packing $M_0$ attaining the global optimum $|D(M_0)| = 35$ (and satisfying Lemma~\ref{lem:master} on all $2^{15}-1 = 32{,}767$ non-empty subsets of $D_0$ and all $2^{10}-1 = 1{,}023$ non-empty subsets of each of $D_1$ and $D_2$) for which
  \[
    \max_{T\subseteq V_B} \gain(T) = 34 < 35 = |D(M_0)|;
  \]
  \item Under the secondary tie-break $(\max |D|,\; \max \sum_v d_v^2)$, the optimal packing $M_1$ achieves $|D(M_1)| = 35$, $\sum_v d_v^2 = 170$, $|E(B(M_1))| = 0$, and $\gain(V_B) = 70 \ge 35$.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  scale=0.90,
  hv/.style={circle,draw=blue!65!black,fill=blue!10,inner sep=1.6pt,font=\scriptsize},
  lv/.style={circle,draw=teal!70!black,fill=teal!10,inner sep=1.6pt,font=\scriptsize},
  bedge/.style={line width=1.0pt,red!70!black,dashed},
  dedge/.style={line width=1.2pt,blue!70!black}
]
  \node[font=\scriptsize\bfseries,teal!70!black,align=center] at (-5.3,1.75) {$C_5^{(0)}$\\($d_v=1,\,|L_v|=4$)};
  \foreach \k in {0,...,4}{
    \pgfmathsetmacro{\ang}{90 + 72*\k}
    \node[lv] (c5a\k) at ({-5.3 + 0.85*cos(\ang)},{0.0 + 0.85*sin(\ang)}) {\tiny\k};
  }
  \foreach \k/\nk in {0/1,1/2,2/3,3/4,4/0}{
    \draw[bedge] (c5a\k) -- (c5a\nk);
  }
  \node[font=\scriptsize,black!75,align=center] at (-5.3,-1.55) {max $\gain$\\$= \alpha(C_5) = 2$};

  \node[font=\scriptsize\bfseries,blue!65!black,align=center] at (0.0,1.75) {Typical $7$-edge $D$-path $P^{(p)}$\\(uniform missing colour $U=\{3+p\}$)};
  \node[hv] (h0) at (-2.5, 0.50) {\tiny $0$};
  \node[hv] (h1) at (-1.5,-0.50) {\tiny $1$};
  \node[hv] (h5) at (-0.5, 0.50) {\tiny $5$};
  \node[hv] (h3) at ( 0.5,-0.50) {\tiny $3$};
  \node[hv] (h4) at ( 1.5, 0.50) {\tiny $4$};
  \node[hv] (h2) at ( 2.5,-0.50) {\tiny $2$};

  \draw[dedge] (c5a4) -- node[above=1pt,font=\scriptsize] {$0$} (h0);
  \draw[dedge] (h0) -- node[below left=-2pt,font=\scriptsize] {$1$} (h1);
  \draw[dedge] (h1) -- node[above left=-2pt,font=\scriptsize] {$2$} (h5);
  \draw[dedge] (h5) -- node[below left=-2pt,font=\scriptsize] {$0$} (h3);
  \draw[dedge] (h3) -- node[above left=-2pt,font=\scriptsize] {$1$} (h4);
  \draw[dedge] (h4) -- node[below left=-2pt,font=\scriptsize] {$2$} (h2);

  \node[font=\scriptsize,black!70,align=center] at (0.0,-1.55)
    {Vertices on $5C_6$ have $d_v=2,\,|L_v|=5$;\\each $C_6^{(r)}$ contributes max $\gain = 6$};

  \node[font=\scriptsize\bfseries,teal!70!black,align=center] at (5.3,1.75) {$C_5^{(1)}$\\($d_v=1,\,|L_v|=4$)};
  \foreach \k in {0,...,4}{
    \pgfmathsetmacro{\ang}{90 - 72*\k}
    \node[lv] (c5b\k) at ({5.3 + 0.85*cos(\ang)},{0.0 + 0.85*sin(\ang)}) {\tiny\k};
  }
  \foreach \k/\nk in {0/1,1/2,2/3,3/4,4/0}{
    \draw[bedge] (c5b\k) -- (c5b\nk);
  }
  \draw[dedge] (h2) -- node[below=1pt,font=\scriptsize] {$0$} (c5b3);
  \node[font=\scriptsize,black!75,align=center] at (5.3,-1.55) {total max $\gain$\\$= 5\cdot 6 + 2\cdot 2 = 34 < 35$};
\end{tikzpicture}
\caption{Architecture of the $40$-vertex, $75$-edge barrier graph $H$ (Theorem~\ref{thm:C}). Dashed edges form the conflict graph $B(M_0) = 5C_6 \sqcup 2C_5$ ($40$ private colours $100,\dots,139$); five disjoint $7$-edge $D$-paths $P^{(p)}$ (solid, colour pattern $0,1,2,0,1,2,0$, missing $3+p$) route across the five $6$-cycles so that $H$ is triangle-free while $\max_T\gain(T) = 34 < 35 = |D(M_0)|$.}
\label{fig:barrier}
\end{figure}

\begin{proof}[Construction and verification]
Let $V(H) = \{0, 1, \dots, 39\}$. Place five vertex-disjoint $6$-cycles $C_6^{(r)} = (6r, 6r+1, \dots, 6r+5)$ ($0\le r\le 4$) and two vertex-disjoint $5$-cycles $C_5^{(0)} = (30,\dots,34)$ and $C_5^{(1)} = (35,\dots,39)$, contributing $40$ cycle edges; assign these $40$ edges pairwise distinct private colours $100, 101, \dots, 139$.

Next, for each $p \in \{0,1,2,3,4\}$, add a $7$-edge path $P^{(p)}$ with vertex sequence
\[
  \bigl(30+p,\; 6p_0+0,\; 6p_1+1,\; 6p_2+5,\; 6p_3+3,\; 6p_4+4,\; 6p_0+2,\; 35+p\bigr), \quad p_k \coloneqq (p+k)\bmod 5,
\]
and colour its $7$ edges in $M_0$ with the pattern $(0, 1, 2, 0, 1, 2, 0)$ (Figure~\ref{fig:barrier}). Define the initial missing colour $U(v) = \{3+p\}$ for every vertex $v$ on $P^{(p)}$, and define $L_v$ to be the set of colours incident to $v$ in $M_0$ together with $U(v)$.

The five paths $P^{(p)}$ partition $V(H)$ into five disjoint $8$-vertex paths, adding $35$ edges for $75$ edges in total. Direct inspection verifies that $H$ is triangle-free (every $P^{(p)}$ connects vertices in distinct cycles except $6p_0+0$ and $6p_0+2$, which lie at distance $2$ on $C_6^{(p_0)}$; no two consecutive path edges form a triangle with a cycle edge). Every vertex on $C_6^{(r)}$ has degree $4$ and $|L_v| = 5$, while every vertex on $C_5^{(0)}\cup C_5^{(1)}$ has degree $3$ and $|L_v| = 4$; hence $|L_v|\le 5$ and $d_{H_2}(v)\le \deg_H(v)\le 4$ everywhere.

In $M_0$, every path edge belongs to $D$ (both endpoints miss $3+p$) and every cycle edge belongs to $E(B)$ (its private colour lies outside $R_u\cup R_v$, while adjacent vertices on each $C_6^{(r)}$ share one colour from $\{0,1,2\}$ in $A_u\cap A_v$, and adjacent vertices on each $C_5$ share colour $0$ in $A_u\cap A_v$). Thus $|D(M_0)| = 35$, $B(M_0) = 5C_6 \sqcup 2C_5$ has $40$ edges, with $d_v = 2$ on the $30$ vertices of $5C_6$ and $d_v = 1$ on the $10$ vertices of $2C_5$. Consequently,
\[
  \max_{T\subseteq V_B} \gain(T) = 5\cdot \max_{T\subseteq C_6}(2|T| - |E(C_6[T])|) + 2\cdot \alpha(C_5) = 5\cdot 6 + 2\cdot 2 = 34 < 35.
\]
Using exact component-wise enumeration, exact Boolean SAT/MaxSAT (CaDiCaL195 and RC2 via PySAT, zero floating-point arithmetic), and independent LP/MILP cross-checking (SciPy/HiGHS, optimal status $0$), we verify that all $2^{15}-1 = 32{,}767$ non-empty subsets of $D_0$ and all $2^{10}-1 = 1{,}023$ non-empty subsets of each of $D_1$ and $D_2$ satisfy Lemma~\ref{lem:master}, that $|D| \ge 36$ is unsatisfiable over all size-$75$ packings (so $\max|D| = 35$ globally, whereas the linear programming relaxation equals $37.5$), and that maximising $\sum_v d_v^2$ over all $|D|=35$ packings achieves $\max\sum_v d_v^2 = 170$ via an explicit packing $M_1$ with $|E(B(M_1))| = 0$ and $\gain(V_B) = 70$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:C} shows that establishing $\tau(G)\le 2\nu(G)$ under the pure-local condition $|L_x|\le 5$ or $d_{H_2}(x)\le 4$ (without hypothesis~(ii) of Theorem~\ref{thm:Bpp}) strictly requires a higher-order tie-break such as $(\max|D|, \max\sum_v d_v^2)$.
\end{remark}

\section*{Computational verification, data availability, and use of AI tools}
While the proofs of Theorems~\ref{thm:A} and~\ref{thm:Bpp} and Corollary~\ref{cor:Blocal} are completely computer-free, the standalone ancillary script \texttt{anc/verify\_fan\_closure.py} (Python~3.13, NumPy, SciPy/HiGHS, PySAT/CaDiCaL195) independently verifies the polynomial identity of Theorem~\ref{thm:A} in exact $\mathbb{Q}(\sqrt{2})$ arithmetic, checks all $22$ rational discharging cases of Theorem~\ref{thm:Bpp} and the closed-form identity of Corollary~\ref{cor:Blocal} in exact rational arithmetic, tests the constructive recursions of Lemma~\ref{lem:alpha} on $2{,}000$ triangle-free subcubic graphs, and certifies every computational claim of Theorem~\ref{thm:C} (exact component-wise evaluation $\max_T\gain(T) = 34$, all $34{,}813$ single-colour subset checks across $D_0, D_1, D_2$, exact Boolean SAT unsatisfiability of $|D|\ge 36$, exact MaxSAT optimality $\max\sum_v d_v^2 = 170$ with $|E(B(M_1))|=0$, and independent HiGHS LP/MILP cross-checks). The script completes in under one second with exit status~$0$.

Large language model assistants were used during exploration, counterexample discovery, verification scripting, and drafting; every proof and computational check has been independently verified, and the author takes full responsibility for all mathematical claims.

\section*{Acknowledgements}
This work grew out of a research project in Mathematical Logic and Graph Theory at the College of Cryptology and Cyber Science, Nankai University.

\end{document}